\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\val}{\nu_2}
\title{Dilation congruences for colored binary partitions with extra unit colors}
\author{Sarvesh Kapre}
\date{December 12, 2026}
\hypersetup{pdftitle={Dilation congruences for colored binary partitions with extra unit colors},pdfauthor={Sarvesh Kapre}}
\begin{document}
\maketitle

\begin{abstract}
For Ulas and \.{Z}mija's colored binary partition coefficients \(c_m(n)\),
we prove the exact dilation valuation in their Conjecture 6.1 for even
\(m\), and both lower bounds for odd \(m\). The proposed sharpness of the
second odd bound fails for every \(m\equiv15\pmod{16}\). A separate Lean
proof verifies the strict bound at \(m=15\) for every positive index.
\end{abstract}

Let \(y=(1-x)^{-1}\), let \(B=\prod_{a\ge0}(1-x^{2^a})^{-1}\), and put
\(C_m=B^m y^m=\sum_{n\ge0}c_m(n)x^n\). This is the series of Ulas and
\.{Z}mija \cite{uz}. Parts of size one have \(2m\) colors and the other
parts have \(m\) colors. Write \(D_m(n)=c_m(4n)-c_m(n)\) and set
\(\val(0)=+\infty\).

\begin{theorem}
For positive integers \(m,n\),
\[
\begin{array}{ll}
\val(D_m(n))=\val(n)+2\val(m)+1
  & (m\equiv0\pmod2),\\
\val(D_m(n))\ge\val(n)+3
  & (m\equiv1\pmod4),\\
\val(D_m(n))\ge\val(n)+\max\{6,\val(m+1)+3\}
  & (m\equiv3\pmod4).
\end{array}
\]
In the middle case equality holds at every odd \(n\). In the last case,
if \(m\equiv15\pmod{16}\), equality with \(\val(n)+6\) never holds.
\end{theorem}

The even formula is the first assertion of Conjecture 6.1, since
\(2\val(2k)+1=2\val(k)+3\). The last clause of that conjecture predicts
infinitely many indices of equality for each given parameter. It fails
already at \(m=15\), where \(c_{15}(4)-c_{15}(1)=48000\) has valuation 7
and the stronger lower bound holds for all indices.

\section{Even sections}

Let \(\Lambda\) take the coefficient of \(x^{2n}\) to that of \(x^n\).
As \(B=yB(x^2)\),
\[
 \Lambda(C_m P(y))=C_m A_mP(y),\qquad
 A_m(y^i)=y^{-m}F_{2m+i}(y),\qquad F_l=\Lambda(y^l).
\]
The polynomials \(F_l\) obey \(F_0=1\), \(F_1=y\) and
\(F_{l+2}=2yF_{l+1}-yF_l\) \cite{kapre}. Write \(f_{l,d}=[y^d]F_l\).
The recurrence gives support \(d\le l\le2d\) and
\(2^{\max(0,2d-l-1)}\mid f_{l,d}\). It also gives \(F_l(1)=1\).
Thus \(A_m\) maps polynomials to polynomials, preserves evaluation at
one, and multiplies the constant coefficient by \((-1)^m\). Define
\[
 G_m=A_m1,qquad Q_m=A_m^2 1-1.
\]
It follows that \(Q_m\) vanishes at zero and one, and
\[
 \sum_{n\ge0}D_m(2^h n)x^n=C_m A_m^h Q_m.
\]
By the binary expansion identity,
\(B\equiv1-x\pmod2\), and hence \(C_m\equiv1\pmod2\).
If \(P(0)=P(1)=0\) and \(2^{-e}P\) is integral and reduces to
\(y^2-y\) modulo two, then \(C_m P(y)\) has coefficient at every odd
index of valuation \(e\), since \([x^n](y^2-y)=n\).

We will use one weight bound that applies to every \(m\). For \(i\ge2\)
set \(w_i=\lfloor(i-1)/2\rfloor\). The subspace of integral polynomials
vanishing at zero and one has basis \(y^i-y\) for \(i\ge2\).
In this basis the matrix of \(A_m\) is
\(f_{2m+i,m+j}-f_{2m+1,m+j}\) in row \(j\), column \(i\).
Hence the divisibility estimate for \(f_{l,d}\), together with
\[
 w_i+\max(0,2j-i-1)\ge w_j+1\qquad(i,j\ge2),
\]
shows that the condition \(2^{e+w_j}\mid[y^j]P\) at every \(j\ge2\)
passes to \(A_mP\) with \(e\) increased by one. To see the weight
inequality, for \(i\ge 2j-1\) use \(w_i\ge j-1\). As \(i\) decreases
from \(2j-1\), the left side is nondecreasing and remains at least
\(j-1\ge w_j+1\). The coefficient of \(y\) is determined by the
zero sum. All coefficients of \(A_m^h P\) are therefore divisible by
\(2^{e+h}\).

\section{Coefficient estimates}

The powers-of-two recurrence is the power-sum recurrence with roots
whose sum is \(2y\) and product is \(y\). Its explicit formula is
\[
 f_{l,d}=(-1)^{l-d}2^{2d-l-1}
        \frac{l}{d}\binom{d}{l-d}\qquad(l,d>0,\ d\le l\le2d).
\]
This follows by substituting the displayed formula into
\(f_{l+2,d}=2f_{l+1,d-1}-f_{l,d-1}\), with the two initial polynomials.
At \(l=2d\) it is interpreted as \((-1)^d\).
In particular, writing \(t_i=[y^i]G_m\) for \(i\ge1\),
\[
 t_i=(-1)^{m-i}\frac{2^{2i}}{(2i)!}
             m^2\prod_{r=1}^{i-1}(m^2-r^2).
\]
This last formula also gives zero if \(i>m\).
For odd \(m\), each odd \(r\) contributes a factor divisible by eight.
Legendre's formula therefore gives
\(\val(t_i)\ge s_2(i)+3\lfloor i/2\rfloor\ge i+1\) for \(i\ge2\),
where \(s_2(i)\) is the number of ones in the binary expansion.
In all cases \(t_1=(-1)^{m-1}2m^2\).

\section{Even color parameters}

Put \(H_m=(-1)^mG_m-1\). The power-sum identity
\(F_{2l}=2F_l^2-y^l\) gives \(H_{2m}=4H_m+2H_m^2\).
Write an even \(m\) as \(2^v u\) with \(u\) odd, and normalize \(H_m\)
by \(2^{2v}\). From \(v=0\) to \(v=1\) the normalized operation is
\(H_u\mapsto H_u+H_u^2/2\). The coefficient of \(y\) has valuation
one. The only contribution of valuation one at degree two is the
square of that coefficient divided by two. Each higher coefficient
has valuation at least its degree, because a contributing pair at
total degree at least three has a factor of degree at least two.
At succeeding steps the normalized operation is
\(h\mapsto h+2^{2v-1}h^2\) with \(v\ge1\). It preserves the two
leading valuations, divisibility by eight at degree three, and
divisibility by \(2^{i-1}\) for \(i\ge4\). For the last assertion,
each term of the new square has valuation at least
\(1+(a-1)+(b-1)=i-1\) when \(a+b=i\).
For degree three the pair has degrees one and two, both of valuation
one before multiplication by \(2^{2v-1}\).

Thus \(S=G_m-1=H_m\) has coefficients at degrees one and two of
valuation \(e=2v+1\), at degree three of valuation at least \(e+2\),
and at each degree \(i\ge4\) of valuation at least \(e+i-2\).
It vanishes at zero and one. The operation \(A_m\) preserves this
shape with \(e\) increased by one, allowing the degree-one
valuation bound to be weak. Indeed, at degree two the input
of degree two contributes valuation exactly \(e+1\), since
\[
 f_{2m+2,m+2}=(-1)^m 2(m+1)^2.
\]
The degree-one contribution is divisible by \(2^{e+2}\), by the
general entry bound. All inputs of degree at least three have that
same divisibility. For each output degree \(j\ge3\), the entry
bound gives valuation at least \(e+2j-3\), which supplies
the required weights. The degree-one bound then follows from the
zero sum. Therefore the ordinary polynomial \(A_m^h S\) divided by
\(2^{e+h}\) reduces to \(y^2-y\) modulo two.

Since \(Q_m=S+A_m S\), the same residue holds for \(A_m^h Q_m\)
with the exponent \(e+h\). Read the coefficient at odd indices
and write each positive \(n\) as \(2^{\val(n)}\) times an odd number
to obtain the exact formula.

\section{Odd color parameters}

Now \(T=G_m+1\) has constant coefficient zero, and \(Q_m=A_mT-T\).
Its input coefficients at positive degrees are the \(t_i\) above.
When \(m\equiv1\pmod4\), the degree-two contribution from the first
input degree has valuation
\(\val(t_1 f_{2m+1,m+2})=2+\val(m+1)=3\).
All other terms in that coefficient, including \(-t_2\), are
divisible by \(16\). This follows from \(\val(t_i)\ge i+1\) for
\(i\ge2\). For \(j\ge3\) the same bounds give valuation at least
\(3+w_j\) for each term. Thus \(Q_m\) has the weighted lower
bound with exponent three and reduces to \(y^2-y\) after scaling.
This proves the second bound and sharpness at odd indices.

Suppose \(m\equiv3\pmod4\), and put \(a=\val(m+1)\ge2\).
Since \(\val(m-1)=1\), the displayed formula for \(t_i\) gives
\[
 \val(t_2)=a+2,\qquad \val(t_3)=a+3,qquad
 \val(t_i)\ge a+4+w_i\quad(i\ge4).
\]
In the last inequality, the factor \(m^2-1\) contributes \(a+1\),
and the other odd factors each contribute at least three.
The resulting bound
\(s_2(i)+a+1+3(\lfloor i/2\rfloor-1)\) is at least \(a+4+w_i\)
for \(i\ge4\).

At degree two, the terms \(t_1 f_{2m+1,m+2}-t_2\) combine to
\[
 \frac23 m^2(m+1)^2(4m-1)
\]
with valuation \(1+2a\). The input of degree three contributes
valuation exactly \(a+3\), because \(f_{2m+3,m+2}\) is odd.
The remaining terms have strictly higher valuation.
When \(a=2\), the two terms of valuation five sum to a multiple
of 64. This proves the needed bound \(\max(6,a+3)\) at degree two.

At degree three the terms from input degree one and from subtracting
\(T\) combine to
\[
 -\frac4{45}m^2(m^2-1)\big(6m^3+16m^2+6m-4\big).
\]
The bracket is divisible by four for odd \(m\), so the combined
valuation is at least \(a+5\). The input degrees two and three
also contribute valuation at least \(a+5\) by the entry bound.
The higher inputs have that same bound from the estimates for \(t_i\).

For output degrees \(j\ge4\), the input degrees \(i\ge2\)
give valuation at least \(a+4+w_j\) by the entry and weight bounds,
as does the term \(-t_j\). The product for \(f_{2m+1,m+4}\) gives
\(\val(t_1 f_{2m+1,m+4})\ge a+5\). Indeed, in addition to \(m+1\),
the numerator contains \(m-1\) and \(m+3\), both even, and
\(2^6/7!\) contributes two to the valuation. For \(j\ge5\),
the numerator product for \(f_{2m+1,m+j}\) runs from \(m-j+2\) to
\(m+j-1\). It has \(j-1\) even factors including \(m+1\).
After the factor \(2^{2j-2}/(2j-1)!\) and \(t_1\) are included,
the valuation is at least \(a+j\). This is at least \(a+3+w_j\).
If \(a=2\), the general entry bound already supplies \(2j-1\),
which is at least \(6+w_j\) for \(j\ge5\).
This verifies the weighted lower bound at every degree with
exponent \(\max(6,a+3)\). Applying the one-step weight bound gives
the final inequality of the theorem.

\par\medskip\noindent{\small\textbf{Proof files and authorship.}
\href{https://github.com/sarveshkapre/discoveries/tree/455bd8e7ad35d92e4be0a9a040e54573e6d30ee2/solves/colored-partitions-61}{Lean source at the proof revision}. Sarvesh Kapre directed the research and reviewed the full mathematical argument. OpenAI Codex developed the arguments, wrote the Lean proofs and drafted the manuscript. The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\end{document}